\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[margin=26mm,top=27mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr}
\definecolor{navy}{HTML}{183653}
\definecolor{linkink}{HTML}{00615F}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=linkink,urlcolor=linkink]{hyperref}
\hypersetup{pdftitle={Definable families of slopes and centralizers of Abel time changes},pdfauthor={Etsuo Kato},
  pdfkeywords={Abel coordinates, definable families, asymptotic slopes, centralizers, iterative roots}}
\newcommand{\statement}[1]{\par\addvspace{.85\baselineskip}\noindent\textbf{\color{navy}#1}\enspace\ignorespaces}
\title{\vspace{-2em}\color{navy}Definable families of slopes and\\centralizers of Abel time changes}
\author{Etsuo Kato}
\date{30 December 2026}
\begin{document}
\maketitle

\begin{abstract}

In a type A expansion of the real ordered additive group defining the integers, the finite limiting unit increments in any one definable family have bounded reduced denominators. Among members for which the limiting increment exists for every real shift and depends continuously on that shift, only finitely many slopes occur. This includes all finite derivative limits in the family. For unequal exponential Abel transitions with nonconstant limiting drift, we deduce that ordinary multiplication is definable if and only if a single definable family contains infinitely many distinct rational time changes. When multiplication is undefinable, the definable differentiable germs tending to infinity that commute with one fixed rational dilation of factor greater than one in Abel time are exactly the positive rational time changes. For two multiplicatively independent rational dilations, the same classification holds for definable germs tending to infinity with a point of continuity on a common tail of commutation. We also give criteria using definable exact and approximate iterative roots.

\par\medskip\noindent \statement{MSC 2020}03C64, 39B12\par\noindent \statement{Keywords}Abel coordinates, definable families, asymptotic slopes, centralizers, iterative roots

\end{abstract}

\section{Two questions about changes of time}

For each fixed positive rational $\rho$, \cite[Theorem 12]{G3} constructs a definable map $D_\rho$ acting as $t\mapsto \rho t$ in Abel time. Section 4 defines the transition and the time coordinate used here. Can a single definable family contain infinitely many of these maps? If we fix just $D_2$, which definable differentiable maps commute with it? The first question concerns uniform definability. The second concerns regularity. Section 5 shows how requiring commutation with both $D_2$ and $D_3$ reduces the regularity needed for the classification to continuity at a single point on a common tail.

We first work in an expansion $\mathcal R$ of $(\mathbb R;<,+)$ defining $\mathbb Z$. Definability allows parameters. Following Hieronymi and Walsberg \cite[Section 1]{HW}, we say the expansion is \textbf{type A} if no definable set dense in a nonempty open interval admits a definable ordering of order type $\omega$. In particular the image of a definable sequence cannot be dense in an interval. Assign to each value its first index and order by those indices.

A tail is an interval $(T,\infty)$. A time function is real-valued and defined on a tail. A definable family $(f_s)_{s\in S}$ has a definable parameter set and a single definable graph in $(s,t,y)$. Tail endpoints may depend on $s$. Germs at $+\infty$ are identified by eventual equality. Write $\Delta f(t)=f(t+1)-f(t)$, with the same convention on integer sequences. Derivatives, products and ratios in analytic arguments are external unless their definability has been established.

\statement{Inputs from \cite{G2}.}In type A, a definable sequence on sufficiently large integers with $\Delta u_n\to0$ converges to a finite limit. If $\Delta^2u_n\to0$, then $u_n=rn+b+o(1)$ with $r\in\mathbb Q$ and $b\in\mathbb R$ \cite[Proposition 8]{G2}. Changing finitely many initial values does not affect these conclusions.

In particular, if $\Delta f(t)\to r$ is finite, integer sampling gives $r\in\mathbb Q$ by taking first differences of the affine asymptotic. Subtracting the now definable function $rt$ and applying \cite[Theorem 9, first part]{G2} gives a definable one-periodic $P$ with
\[
\sup_{0\le u\le1}|f(n+u)-r(n+u)-P(u)|\longrightarrow0.
\]
This requires no continuity. These single-function conclusions supply the background for the family bounds below.

\statement{Related work.}Hieronymi and Walsberg \cite[Theorem D(3) and Proposition 7.3]{HW} prove finiteness of definable families of linear functions on $[0,1]$ under the assumption that the expansion admits no weak pole. A weak pole \cite[Definition 7.2]{HW} is a definable family of continuous maps $h_d:[0,d]\to\mathbb R$ indexed by a relatively closed subset of $(0,\infty)$ accumulating at zero, with a fixed interval $[0,\eta]$, $\eta>0$, contained in every image. Theorem 2 obtains finiteness and rationality from type A and definability of the integers, allowing weak poles. The distinction matters here because every Abel transition in Section 4 admits a weak pole.

Savatovsky \cite[Section 5.1, Question 5.1]{Sa} asks when expanding a semibounded o-minimal structure by a set makes a new total linear map definable. The distinction between individual maps and families already arises for rational slopes. For each fixed $p\in\mathbb Z$ and $q\in\mathbb Z_{>0}$, the equation $qy=px$ defines the graph of multiplication by $p/q$ using repeated addition. These formulas depend on $p$ and $q$. Under the hypotheses of Theorem 2, no single definable family can contain infinitely many distinct such maps.

In the o-minimal setting, one branch of the growth dichotomy of Miller and Starchenko \cite{MS} gives approximation of unary functions by additive maps up to an error with finite limit. Our integer predicate precludes o-minimality. Here a periodic term can persist, and the question is which slopes can occur together. A related finiteness condition appears in Block Gorman \cite[Theorem B]{BG} in the study of model companions for expansions by dense subgroups. There the germs of uniformly definable local endomorphisms are taken at the identity. Here we obtain additive maps by taking limits of increments at infinity.

\section{Uniform bounds in a definable family}

\statement{Theorem 1 (denominators).}Assume $\mathcal R$ is type A. In any definable family of time functions, the finite limits of $\Delta f_s(t)$ are rational with reduced denominators bounded by a constant depending only on the family.

\begin{proof}
Restrict to the definable set of parameters for which the finite limit $r_s$ exists. Rationality follows from Section 1. For each positive integer $m$, finite telescoping gives
\[
L(s,m)=\lim_{t\to\infty}\big(f_s(t+m)-f_s(t)\big)=m r_s.
\]
The graph of $L$ is uniformly definable in $(s,m)$ by the limit formula on the left. For each $\epsilon>0$ its cutoff may depend on $s,m,\epsilon$. No multiplication of variables occurs in the formula.

The reduced denominator of $r_s$, including denominator one for zero, equals
\[
d(s)=\min\{m\in\mathbb Z_{>0}:L(s,m)\in\mathbb Z\}.
\]
Let $U$ consist of the fractional parts of all $L(s,m)$. The floor function is definable using $\mathbb Z$. For each $x\in U$ let $\delta(x)$ be the least $d(s)$ among representations of $x$. This minimum exists even for uncountable parameter sets. Each level $\delta(x)=D$ lies in the finite grid $\{0,1/D,\ldots,(D-1)/D\}$.

If denominators were unbounded, $U$ would contain arbitrarily fine full grids, since a reduced numerator permutes the residues modulo its denominator. Thus $U$ would be dense in $(0,1)$. Ordering by $(\delta(x),x)$ lexicographically gives a definable order of type $\omega$ since the set is infinite and each element has finitely many predecessors. This contradicts type A.
\end{proof}

\statement{Theorem 2 (finite slopes).}Under the same hypotheses, consider those members for which
\[
A_s(h)=\lim_{t\to\infty}\big(f_s(t+h)-f_s(t)\big)
\]
exists finitely for every real $h$ and is continuous at $h=0$. Only finitely many functions $A_s$ occur. Each has the form $A_s(h)=r_s h$ with $r_s\in\mathbb Q$, and each corresponding member satisfies $f_s(t)=r_s t+b_s+o(1)$.

\begin{proof}
Existence for every $h$ and continuity at zero are first-order conditions using order and addition. Splitting the increment at $t+h$ shows $A_s(h+k)=A_s(h)+A_s(k)$. Continuity at zero gives continuity everywhere, so the identity on rational arguments extends to $A_s(h)=A_s(1)h$ for real $h$.

By Theorem 1 the reduced denominators of $r_s=A_s(1)$ are bounded. When $r_s\ne0$, reverse the coordinates of the graph of $A_s$ to obtain a definable family of inverse functions. Each inverse has constant unit increment $1/r_s$. Applying Theorem 1 to this family bounds the absolute reduced numerators of the original slopes. Including zero leaves only finitely many possibilities.

For the last assertion use the periodic approximation of Section 1. For each fixed $h$, the limit of $f_s(n+h)-f_s(n)$ is both $r_s h$ and $r_s h+P_s(h)-P_s(0)$. Thus $P_s$ is constant.
\end{proof}

\statement{Relation to \cite{HW}.}Once linearity is established, the restrictions $A_s|_{[0,1]}$ form a definable family and determine the slopes by evaluation at one. In the absence of a weak pole, \cite[Proposition 7.3]{HW} therefore gives the finiteness conclusion directly. The proof above uses the integer grids of Theorem 1 in both directions and works also in the presence of a weak pole.

\statement{Remark 2A (a consequence for type C).}Suppose an expansion of $(\mathbb R;<,+)$ defines $\mathbb Z$ and a single definable family of linear maps $\mathbb R\to\mathbb R$ containing infinitely many distinct maps. Then it is type C in the sense of \cite[Section 1]{HW}, meaning that it defines every compact subset of $\mathbb R^n$ for every positive integer $n$.

Indeed, for a member $f_s(t)=r_s t$ the limiting increment at shift $h$ is $r_s h$. Thus Theorem 2 rules out type A, so the expansion admits a dense definable $\omega$-order. The restrictions to $[0,1]$ remain distinct because their values at one distinguish the maps. By the contrapositive of \cite[Proposition 7.3]{HW}, the expansion admits a weak pole. Together these two facts imply type C by \cite[Theorem C]{HW}. Example 1 in Section 6 shows the role of the integer hypothesis.

For comparison, Fornasiero, Hieronymi and Walsberg \cite[arXiv v2, Theorem 3.9(2)]{FHW} obtain definability of every compact set from a definable dense $\omega$-orderable set $D$ and a single definable scalar map with coefficient outside the field generated by $D$. Remark 2A starts with the integers and a uniform family. It imposes no such condition on an individual coefficient.

\statement{Corollary 3 (derivatives).}Under the hypotheses of Theorem 1, consider all members that are differentiable on a tail and whose derivatives have extended limits. These limits form a finite subset of $\mathbb Q$. Each of these members has the affine asymptotic of Theorem 2.

\begin{proof}
If $f_s'\to r$ finitely, the mean value theorem gives $A_s(h)=rh$ for each fixed shift, including negative shifts. This places the member in Theorem 2 without having to define the locus of derivative convergence. If $f_s'\to+\infty$, then eventually $f_s'>1$, so $f_s$ is strictly increasing and unbounded on a tail. Its definable inverse has derivative tending to zero. The inverse's integer samples have vanishing increments but are unbounded, contrary to \cite[Proposition 8]{G2}. Negation handles $-\infty$.
\end{proof}

\section{Commuting with one dilation}

\statement{Theorem 4 (differentiable centralizer).}Suppose $\mathcal R$ is type A. Let $g$ be a definable time function differentiable on a tail. If for a fixed real $a>1$ one has $g(at)=ag(t)$ eventually, then $g(t)=rt$ eventually for some $r\in\mathbb Q$.

\begin{proof}
We recover every late derivative value from one sequence. Choose $T\ge0$ so that the identity and differentiability hold on $(T,\infty)$, and fix any $x>T$. Put
\[
n_j=\lfloor a^j x\rfloor,\qquad h_j=a^{-j},\qquad z_j=n_jh_j.
\]
Then $z_j\le x<z_j+h_j$. For large $j$ both endpoints are in the tail, as are all their forward dilates. Iterating the identity externally gives
\[
g(n_j+1)-g(n_j)=\frac{g(z_j+h_j)-g(z_j)}{h_j}\longrightarrow g'(x).
\]
Indeed, the linear approximation at $x$ has error $o(h_j)$ at each endpoint since both distances to $x$ are at most $h_j$. No continuity of $g'$ or definability of the powers of $a$ is required.

The closure of the range of the definable sequence $\Delta g(n)$ restricted to integers $n>T$ therefore contains all late derivative values. By Darboux's theorem for derivatives, two distinct values would put a nondegenerate interval in this closure, contradicting type A. Hence $g'$ is constant on a tail. The mean value theorem gives $g(t)=rt+b$ there. The dilation identity forces $b=0$, and Section 1 gives rationality of $r$.
\end{proof}

\statement{Comparison with regularity at a fixed point.}Farinelli \cite[Introduction]{Fa} recalls that a homeomorphism of the closed half-line commuting with a nontrivial positive dilation and differentiable at zero is itself a dilation. Indeed, the ratio to the input is unchanged along a dilation orbit and tends to the derivative along the orbit approaching zero. At infinity the corresponding argument works whenever $g(t)/t$ has a limit, by following the orbit forward. For positive $g$ tending to infinity the change of coordinates $s=1/t$ gives $G(s)=1/g(1/s)$ with $G(0)=0$ and $G(s)/s=t/g(t)$. Theorem 4 assumes no derivative at this endpoint. Type A and definability allow interior derivatives to determine the germ. Without those restrictions, $t(1+\epsilon\sin(2\pi\log t/\log a))$ commutes with dilation by $a$ and is strictly increasing for sufficiently small positive $\epsilon$, yet its ratio to $t$ oscillates.

\statement{Remark 4A (continuous derivative).}For $C^1$ functions there is also a short route via \cite[Corollary 10]{G2}. Differentiation gives $g'(at)=g'(t)$, so $v\mapsto g'(e^v)$ is continuous and eventually periodic, hence uniformly continuous on a tail. Since $\log(t+u)-\log t\to0$ uniformly for $0\le u\le1$, the derivative oscillation on $[t,t+1]$ tends to zero. The cited corollary gives a rational derivative limit, which dilation invariance makes constant on a tail.

\statement{Lemma 4B (integer samples).}Suppose $\mathcal R$ is type A and $g$ is a definable, eventually nondecreasing time function tending to $+\infty$. If $\Delta^2g(n)\to0$ on the integers, then $g(t)/t\to r$ for some $r\in\mathbb Q_{>0}$. If in addition $g(at)=ag(t)$ eventually for a fixed real $a>1$, then $g(t)=rt$ on a tail.

\begin{proof}
By \cite[Proposition 8]{G2}, $g(n)=rn+b+o(1)$ for rational $r$. Divergence excludes $r\le0$. For large $n$ and $n\le t<n+1$,
\[
\frac{g(n)}{n+1}\le\frac{g(t)}t\le\frac{g(n+1)}n,
\]
since $g(n)>0$ eventually. Both bounds tend to $r$. With the additional identity, fix any sufficiently large positive $t$. Then $g(t)/t=g(a^jt)/(a^jt)\to r$ as $j\to\infty$.
\end{proof}

This argument needs no continuity. Theorem 4, in turn, does not assume monotonicity or a bound on second differences.

\section{Abel time changes}

Let $p\ne q$ be real. On invariant open right rays let $A,B$ be $C^2$ functions with positive derivatives satisfying
\[
A(e^x-p)=A(x)+1,\qquad B(e^x-q)=B(x)+1.
\]
Set $H=A\circ B^{-1}$ on its common time tail and name its graph in $\mathcal M=(\mathbb R;<,+,H)$. Assume the continuous one-periodic limiting drift $P$ in $H(t)-t=P(t)+o(1)$ is nonconstant, as holds for analytic coordinates \cite[Lemma 3.1 and Section 1]{G}, \cite[Section 1]{G3}.

By \cite[Proposition 1.2]{G}, $\mathcal M$ defines the time integers, and failure of type A implies definability of ordinary multiplication on the time line. Thus whenever multiplication is undefinable we may apply Sections 1--3. The finite levels in Theorem 1 avoid any appeal to the stronger countable-set criterion of \cite[Theorem 7.1]{G}.

\statement{Why weak poles occur.}By \cite[Proposition 1.2]{G}, $\mathcal M$ defines an ordered field isomorphic to the real field on a bounded open interval $I$ with its usual order. This is the field-type condition of \cite[Section 1]{HW}. To see the weak pole directly, choose $c$ and $\eta>0$ with $[c,c+\eta]\subset I$. For each $0<d\le\eta$ let $L_d$ be the increasing affine map in this interval field sending $c,c+d$ to $c,c+\eta$, respectively. Its coefficients are uniquely determined by the two endpoint equations, hence definable uniformly in $d$. The field order gives the usual topology on $I$, so $L_d$ is continuous. Using ordinary time addition and subtraction, $h_d(x)=L_d(c+x)-c$ maps $[0,d]$ continuously onto $[0,\eta]$. The index set $(0,\eta]$ is relatively closed in $(0,\infty)$.

Let $K$ be the interpreted field of \cite[Lemma 1 and Theorem 2]{G3} and $Y$ the definable increasing bijection from a time tail to a field tail of \cite[Theorem 3]{G3}. We identify $K$ externally with the real field. In these coordinates $Y$ is $C^1$ with positive derivative, so its inverse is $C^1$ as well. Definability on $K$ uses the full induced structure. Quotient parameters may be replaced by representatives.

For any real $\rho>0$ write externally
\[
D_\rho=Y\circ(t\mapsto\rho t)\circ Y^{-1}.
\]
For each fixed positive rational $\rho$ this germ is definable \cite[Theorem 12]{G3}. All identities of field-tail maps below are identities of germs at $+\infty$. Such a map is defined on a tail of $K$ and takes values in $K$. For maps tending to $+\infty$ the pullback $g=Y^{-1}\circ F\circ Y$ is defined on a time tail.

\statement{Corollary 5 (families of time changes).}Ordinary multiplication on the time line is definable if and only if some definable family of field-tail maps contains $D_\rho$ as germs for infinitely many distinct positive rational $\rho$. Other members are unrestricted.

\begin{proof}
With multiplication, use all positive real time scalars as parameters and conjugate by $Y$. Conversely, restrict to members tending to $+\infty$, a definable condition, and pull them back by $Y$. Use pairs $(s,c)$ as indices, requiring that for every $t>c$, $Y(t)$ and $F_s(Y(t))$ are defined and $F_s(Y(t))$ belongs to the image of $Y$. This condition is definable and each retained $s$ admits such a cutoff by divergence. Restrict the pullback to $t>c$. The resulting definable family contains the germs $t\mapsto\rho t$ for the indicated scalars. If multiplication were undefinable, Corollary 3 would allow only finitely many of their slopes. We never select the rationally indexed members by a formula.
\end{proof}

\statement{Corollary 6 (centralizer on the field tail).}Fix $a\in\mathbb Q$, $a>1$. If ordinary multiplication is undefinable, the definable differentiable field-tail germs tending to $+\infty$ and commuting with $D_a$ are precisely
\[
\{D_\rho:\rho\in\mathbb Q_{>0}\}.
\]
Consequently multiplication is definable exactly when there exists such a commuting germ distinct from every positive rational time change.

\begin{proof}
The pullback is differentiable and satisfies $g(at)=ag(t)$. Theorem 4 gives $g(t)=rt$ eventually, with $r$ rational and positive by divergence. Conversely all the listed germs commute with $D_a$. When multiplication is definable, $D_{\sqrt2}$ supplies the additional germ.
\end{proof}

The proof also works for any real $a>1$ if commutation is imposed externally. Indeed, when multiplication is undefinable and $a$ is irrational, $D_a$ cannot itself be definable, since its pullback would have irrational constant unit increment.

For comparison, Hieronymi and Tychonievich \cite[Theorem B]{HT} obtain multiplication from the ordered additive group, the natural numbers and a scalar map with nonquadratic irrational coefficient. In our setting a definable irrational scalar on a tail extends to the whole line by taking differences at two sufficiently large inputs. Even a quadratic irrational scalar suffices here, since its integer multiples modulo one give a dense sequence and \cite[Proposition 1.2]{G} applies. This last implication uses the Abel transition.

\section{Approximate and exact iterative roots}

For classical work on fractional iteration of differentiable functions see Kuczma \cite{Ku}. Here we ask when a root can be defined in the given expansion. The existence of a numerical root alone imposes no such restriction.

\statement{Proposition 7 (approximate roots).}Fix $a\in\mathbb Q$, $a>1$, and an integer $k\ge2$ with $a^{1/k}\notin\mathbb Q$. Multiplication is definable if and only if there is a definable field-tail map $F$ tending to $+\infty$ whose pullback $g$ is eventually nondecreasing and satisfies
\[
\Delta^2 g(n)\longrightarrow0\quad(n\in\mathbb Z,\ n\to+\infty),
\qquad
\frac{g^{\circ k}(t)}{t}\longrightarrow a.
\]
The first condition is first-order on the time line. The ratio is evaluated externally.

\begin{proof}
With multiplication take $F=D_{a^{1/k}}$. Otherwise $\mathcal M$ is type A and Lemma 4B gives $g(t)/t\to r$ for some $r\in\mathbb Q_{>0}$. Put $t_0=t$ and $t_{i+1}=g(t_i)$. Each $t_i$ tends to infinity for fixed $i$, so the product of $t_{i+1}/t_i$ for $0\le i<k$ tends to $r^k$. This contradicts $r^k=a$.
\end{proof}

\statement{Corollary 8 (exact roots).}For rational $a>1$ and integer $k\ge2$, if multiplication is undefinable, a definable differentiable field-tail map $F$ tending to $+\infty$ satisfies $F^{\circ k}=D_a$ if and only if $a^{1/k}$ is rational and $F=D_{a^{1/k}}$ as germs. In particular, for irrational $a^{1/k}$ the existence of a definable differentiable root tending to $+\infty$ is equivalent to definability of multiplication. The same equivalence holds with $C^1$ in place of differentiability.

\begin{proof}
A map commutes with its own iterate. Apply Corollary 6 and use $D_\rho^{\circ k}=D_{\rho^k}$. With multiplication the positive numerical root supplies a definable $C^1$ witness.
\end{proof}

For a $C^1$ exact root, Proposition 7 also applies when the numerical root is irrational. The pullback is eventually injective since its iterate is injective, hence increasing by continuity and divergence. The oscillation estimate of Remark 4A and the mean value theorem on two consecutive unit intervals give $\Delta^2g(n)\to0$. For rational $a^{1/k}$ the canonical root always exists, but a distinct definable differentiable root tending to infinity would imply multiplication.

\statement{Two commuting dilations.}Matkowski \cite[Theorem 2]{Ma} treats commutation with two elements of an iteration group. His local version \cite[Theorem 6]{Ma} applies directly on a tail. Proposition 9 is its dilation case in Abel time. We give the short proof to specify the domain of the continuity assumption.

\statement{Proposition 9 (Matkowski, dilation case).}Let $a,b>1$ be real with $\log a/\log b\notin\mathbb Q$. Let $F$ be a field-tail map tending to $+\infty$ and put $g=Y^{-1}\circ F\circ Y$. Suppose that on a common tail $(T,\infty)$ with $T>0$, the pullback is positive and satisfies
\[
g(at)=a g(t),\qquad g(bt)=b g(t).
\]
These identities express commutation with $D_a$ and $D_b$. If $g$ is continuous at one point of this tail, then $F=D_\lambda$ as germs for some real $\lambda>0$. In particular, a $k$th iterative root of $D_a$ satisfying these hypotheses is $D_{a^{1/k}}$.

\begin{proof}
In \cite[Theorem 6]{Ma} take the iteration group $f^u(t)=e^u t$ on $(0,\infty)$, the invariant subinterval $(T,\infty)$ and the two times $\log a,\log b$. The group is continuous and $f^1$ is an increasing fixed-point-free bijection. The conclusion is $g=f^c$ on the subinterval for some $c\in\mathbb R$.

Directly, set $h(v)=g(e^v)/e^v$ for $v>\log T$. Write $\alpha=\log a$ and $\beta=\log b$. Extend $h$ to the line by setting $\widetilde h(v)=h(v+n\alpha)$ for any sufficiently large positive integer $n$. The first identity makes this independent of $n$ and preserves the original values. Applying the second identity after the same shift at $v$ and $v+\beta$ shows that $\beta$ is also a period.

The subgroup $\Lambda=\mathbb Z\alpha+\mathbb Z\beta$ is dense by irrationality of $\alpha/\beta$. Let $v_0$ be the logarithm of the given continuity point. For every $v$ choose $\ell_n\in\Lambda$ with $v+\ell_n\to v_0$. Then
\[
\widetilde h(v)=\widetilde h(v+\ell_n)\longrightarrow \widetilde h(v_0).
\]
Thus $g(t)=\lambda t$ for $t>T$ with $\lambda=\widetilde h(v_0)>0$. The root identity gives $\lambda^k=a$.
\end{proof}

\statement{Corollary 10 (definable centralizer of two dilations).}Fix rational $a,b>1$ with $\log a/\log b\notin\mathbb Q$. If ordinary multiplication is undefinable, the definable field-tail germs tending to $+\infty$ that commute with $D_a,D_b$ and have a point of continuity on a common tail of commutation are exactly the $D_\rho$ for $\rho\in\mathbb Q_{>0}$. The existence of such a definable germ outside this list is equivalent to definability of multiplication.

\begin{proof}
Continuity transfers through $Y$ and $Y^{-1}$. We take the common tail as in Proposition 9, so the pullback is defined and positive there. A continuity point propagates to all its forward $a$-dilates by $g(t)=a g(t/a)$ for $t>aT$. Thus the condition is unchanged by passing to a smaller tail. Proposition 9 makes the unit increment of the definable pullback constant, equal to $\lambda$. If multiplication is undefinable, Section 1 gives $\lambda\in\mathbb Q$. Every listed germ satisfies the hypotheses. With multiplication, $D_{\sqrt2}$ supplies a definable witness outside the list.
\end{proof}

In particular, an eventually nondecreasing map has a continuity point on every sufficiently late tail, since a monotone real function has at most countably many discontinuities. The pair $2,3$ qualifies by unique factorization. Example 3 in Section 6 illustrates the limitation of a single dilation.

\section{Limits of the hypotheses}

\statement{Example 1 (omitting the integers).}Consider the expansion of the ordered additive real group by the graph of $(u,x)\mapsto ux$ on $2^{\mathbb Z}\times\mathbb R$. This expansion is type A \cite[Section 1, discussion following Theorem D]{HW}. The functions $f_u(t)=ut$ form a definable family, and their limiting increments $A_u(h)=uh$ have infinitely many slopes. Even the unit increments have unbounded reduced denominators, by taking $u=2^{-n}$. Thus both Theorems 1 and 2 need the integer hypothesis in general.

Indeed, if $\mathbb Z$ were definable, then so would be the positive dyadic rationals, by multiplying positive integers by the named powers of two. The value $1/u$ is obtained by solving $ux=1$. To order the pairs $(u,m)$ with $m\in\mathbb Z_{>0}$ use the key $\max(u,1/u,m)$ and break ties lexicographically. Every bounded key range contains only finitely many pairs. Taking the first pair for each value $um$ would give a definable order of type $\omega$ on a dense subset of $(0,\infty)$, contradicting type A.

\statement{A common structure for Examples 2 and 3.}Consider the ordered additive real group expanded by predicates for all subsets of $\mathbb Z^n$ for every $n\ge1$. This expansion is type A.

Write each real as its integer and fractional parts. In these coordinates order is lexicographic and addition splits into two cases according to the carry. Every definable set is a finite union of products of integer sets and semilinear fractional sets. Use the relational language with the graph $x+y=z$ of addition, introducing auxiliary variables for composite terms. Integer predicates require all fractional parts to vanish. The product description then holds for atomic formulas by the carry rule and the order description and is preserved by Boolean operations and projection, using linear elimination on the fractional coordinates.

In particular a definable subset of $(0,1)$ is a finite union of points and intervals. A set ordered in type $\omega$ is countable, so it cannot be dense in any interval, after restricting to a subinterval of a translated unit interval. Multiplication is therefore undefinable, since otherwise the rationals could be enumerated definably by integer pairs.

\statement{Example 2 (unbounded numerators).}The family $f_m(t)=m\lfloor t\rfloor$ for $m\in\mathbb Z$ is definable by the integer multiplication predicate. Its unit increments are $m$. Thus the bound of Theorem 1 does not extend to numerators in general.

\statement{Example 3 (one dilation).}For $u=2^{j+1}$, $j\ge0$ integral, set
\[
g(t)=
\begin{cases}
t+u/2 & u\le t\le 3u/2,\\
2t-u & 3u/2\le t\le 2u.
\end{cases}
\]
The allowed $u$ form a named integer set. The formulas agree at all joins and the slopes lie between one and two, so $g$ is strictly increasing and bi-Lipschitz. The first piece maps into the second piece of the same block, giving $2(t+u/2)-u=2t$ on composition. The second maps into the first piece of the next block, giving $(2t-u)+u=2t$. Thus $g^{\circ2}(t)=2t$, although $\Delta^2g(3u/2-1)=1$ for every block. This continuous root also commutes with doubling. Its ratio to the input takes the values $3/2$ and $4/3$ at $u$ and $3u/2$, respectively, so it cannot commute with tripling by the period argument of Proposition 9. The nonvanishing second differences also show why Lemma 4B needs its sampling hypothesis. This example shows the limitation of continuity alone in general type A structures. Whether such a phenomenon occurs for an Abel transition is a separate question.

For unequal analytic transitions, constructing a definable differentiable square root of $D_2$ tending to infinity in every case is equivalent by Corollary 8 to the open multiplication problem of \cite{G} and \cite{G3}. The criteria here leave that existence question open.

\section*{AI assistance}
\begingroup\small
OpenAI ChatGPT (GPT-6.3 Astra) developed the arguments, drafted and revised the manuscript, checked the proofs and consulted the literature. Its contributions include the fixed-shift formulation and the proof under differentiability alone. Anthropic Claude Opus 5.6 and Google Gemini 3.1 Pro reviewed five successive drafts. In the first round Claude identified overlap with \cite{G2} and suggested the denominator ordering, the centralizer formulation, the family equivalence, the rational-root observation, the $C^1$ argument and Examples 2 and 3 in Section 6. In the second round Claude suggested the fixed-point comparison, Lemma 4B, Corollary 10 and additional literature. 

In the third round Claude pointed out \cite[Proposition 7.3]{HW} and \cite[Theorem 2]{Ma} and suggested the one-point continuity formulation and Example 1. ChatGPT identified the direct local application of \cite[Theorem 6]{Ma}. In the fourth round Claude suggested the type C consequence in Remark 2A. In the fifth round both models reviewed that argument, and Claude identified \cite{Sa} and \cite{FHW} for comparison. Both models checked the revised two-dilation argument and the examples. Gemini distinguished uniform definability from uniform convergence, reviewed the revised proofs and suggested editorial corrections.
\par\endgroup
\end{document}